\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Arithmetical Criterion for Rigidity in Compositional Truth},pdfauthor={Belle L.}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\PA}{\mathsf{PA}}
\newcommand{\CT}{\mathsf{CT}_0}
\newcommand{\co}{\mathsf{Comp}}
\newcommand{\sn}{\mathsf{Sent}}
\newcommand{\pr}{\mathsf{Pr}}
\newcommand{\cn}{\mathsf{Con}}
\newcommand{\rf}{\mathsf{RFN}}
\newcommand{\om}{\Omega}
\newcommand{\num}[1]{\overline{#1}}
\newcommand{\code}[1]{\ulcorner #1\urcorner}
\newcommand{\crit}{\mathsf{Cr}}
\newcommand{\inst}{\mathsf{inst}}
\newcommand{\C}{C^{\forall}_0}
\newcommand{\reg}{\mathsf{REG}}

\newcommand{\eps}{\varepsilon}
\newcommand{\I}{\mathsf{I}\Delta_0}
\newcommand{\N}{\mathbb{N}}
\title{An Arithmetical Criterion for Rigidity\\ in Compositional Truth}
\author{Belle L.}
\date{}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{logicalanddisplay}{22C0}
\pdfglyphtounicode{logicalandtext}{22C0}
\pdfglyphtounicode{logicalordisplay}{22C1}
\pdfglyphtounicode{logicalortext}{22C1}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{mapsto}{007C}
\let\plainmapsto\mapsto
\renewcommand{\mapsto}{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF21A6> >> BDC}\plainmapsto\pdfliteral direct{EMC}}}
\let\plainne\ne
\renewcommand{\ne}{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF2260> >> BDC}\plainne\pdfliteral direct{EMC}}}
\let\plainL\L
\renewcommand{\L}{\leavevmode\pdfliteral direct{/Span << /ActualText <FEFF0141> >> BDC}\plainL\pdfliteral direct{EMC}}
\let\plainl\l
\renewcommand{\l}{\leavevmode\pdfliteral direct{/Span << /ActualText <FEFF0142> >> BDC}\plainl\pdfliteral direct{EMC}}
\fi
\begin{document}
\maketitle
\begin{abstract}
We construct a family of primitive recursive idempotents on sentence
codes, one for each primitive recursive test. Precomposition with any
of them preserves compositional truth with bounded induction on the
same arithmetic structure. Suppose that the test never succeeds on a
standard input. On a given countable model admitting a truth predicate,
some such predicate changes under precomposition exactly when the model
contains a successful input. Accordingly, the truth theory proves
agreement on all sentences exactly when it proves the arithmetical
assertion that the test never succeeds. A test for proofs of a
G\"odel sentence gives a single idempotent which fixes every standard
number yet changes truth in a countable model.
\end{abstract}

\section{The question and the criterion}

Suppose a primitive recursive operation $\beta$ on sentence codes has
the following property. In every model of $\CT$, if $T$ is the truth
predicate, then $T^\beta(s)=T(\beta(s))$ is again a truth predicate for
the same theory on the same arithmetic structure. Must the two
predicates agree on all sentences?

For each standard arithmetic sentence the answer is yes, by
disquotation. The question concerns the single assertion
\[
 R_\beta=\forall s\bigl(\sn(s)\to
                  (T(s)\leftrightarrow T(\beta(s)))\bigr),
\]
which ranges also over nonstandard sentence codes. A pair of distinct
truth predicates on one structure would leave the question open. Here
one is to be defined from the other by a fixed operation on syntax, and
this definition must work in every model. Fujimoto \cite[Definition~25]{Fujimoto}
studies relative truth definability as a way of comparing theories.
Here both theories are the same, and we ask what the definition
can do to a given truth predicate.

We work over Peano arithmetic. The terms of the coded language are
built from variables and $0,S,+,\times$. Its atomic formulas are
equations and its logical primitives are $\neg,\land,\exists$.
For $\eps\in\{0,1\}$ let $E_\eps$ be the following presentation
of $\CT$. Along with $\PA$, take the compositional clauses $\co(T)$
and bounded induction $\I(T)$ with parameters. The outer language
for induction has $T$ and the usual order $<$, with quantifiers
bounded by terms. Closed equations are evaluated
by term value, negation and conjunction by their Boolean operations,
and the quantifier clause is
\[
 T(\exists x\,m(x))\ \leftrightarrow\ \exists a\,T(m(\num a)).
\]
Here $\num a=S^a0$, and the clause includes vacuous quantifiers.
All clauses apply to internal syntax. In $\co(T)$ we include
simultaneous regularity ($\reg$). In an internal formula substitute
two lists of closed terms for the same list of distinct free variables.
If corresponding terms have equal values and both results are
sentences, the two sentences agree in truth value.
When $\eps=1$ add $\forall s(T(s)\to\sn(s))$. When $\eps=0$
there is no such axiom, and bounded induction still concerns the whole
predicate.

One can ask the question just for the clauses. Given
$\PA\vdash\forall s\,(\sn(s)\to\sn(\beta(s)))$, does
\[
           E_\eps\vdash\co(T^\beta)\qquad\text{imply}\qquad
           E_\eps\vdash R_\beta\ ?
\]
We shall obtain a negative answer even under the hypothesis of
preservation of the whole theory in every model.

A program always means a fixed standard parameter-free primitive
recursive program interpreted by its arithmetic graph. We distinguish
programs even if they compute the same function on $\N$. For a
program $f$ call $j$ a \emph{hit} if $f(j)=1$, and put
\[
 N_f=\forall j\, f(j)\ne 1.
\]
Write $\C$ for the typed numeral theory with primitive
$\neg,\land,\forall$, the universal counterpart of the displayed
clause, and bounded truth induction. Regularity is derivable in $\C$.
Section~\ref{prelim} shows that $\C$ and the two $E_\eps$ admit
expansions of exactly the same arithmetic structures.

Call $U$ a \emph{separating predicate} for $\beta$ on $M$ if
$(M,U)$ and $(M,U^\beta)$ both satisfy $E_1$ and there is an
internal sentence code $e$ such that
\[
 e>\num n^{M}\quad(n\in\N),\qquad U(e),\qquad \neg U^\beta(e).
\]
In particular the same pair works for $E_0$.

\begin{theorem}\label{main}
There is an effective construction $f\mapsto\rho_f$ of programs
with the following properties.
\begin{enumerate}
\item[\rm (i)] For every $f$, $\PA$ proves totality and uniqueness
of the output, preservation of sentence codes, fixation of
nonsentences and
$\forall s\,\rho_f(\rho_f(s))=\rho_f(s)$.
For either $\eps$ and every sentence $\varphi$ in the language with
truth,
\begin{align*}
 (M,U)\models E_\eps&\ \Longrightarrow\ (M,U^{\rho_f})\models E_\eps,\\
 E_\eps\vdash\varphi&\ \Longrightarrow\
                   E_\eps\vdash\varphi[T^{\rho_f}/T].
\end{align*}
In particular $E_\eps\vdash\co(T^{\rho_f})$.
\end{enumerate}
Suppose now that $\N\models N_f$. Then $\rho_f$ fixes each
standard numeral in every model of $\PA$, and the following hold.
\begin{enumerate}
\item[\rm (ii)] For every countable $M\models\PA$, a separating
predicate for $\rho_f$ exists on $M$ if and only if
\[
  (\exists V\subseteq M)\ (M,V)\models\C
             \qquad\text{and}\qquad M\models\neg N_f.
\]
\item[\rm (iii)] For either $\eps$,
\[
   E_\eps\vdash R_{\rho_f}\quad\Longleftrightarrow\quad
   E_\eps\vdash N_f.
\]
\item[\rm (iv)] The program $\rho_f$ is a counterexample to rigidity
with all the properties in \textup{(i)}, fixing every standard number,
with a countable separating model and with
$E_\eps\nvdash R_{\rho_f}$ for both $\eps$, if and only if
$\C\nvdash N_f$.
\end{enumerate}
\end{theorem}

The quantifier over $V$ in (ii) matters. We may change the predicate
while keeping the given arithmetic model. Indeed, whenever a
separating predicate exists, its image under the same operation
satisfies $R_{\rho_f}$ by idempotence, though $N_f$ is false there.
Thus (iii) compares two provability assertions. Section~\ref{applications}
gives the corresponding results for arithmetic extensions and two
specific counterexamples.

The family in the theorem is defined in Sections~\ref{levels}--\ref{program}.
Suppose the least hit $p$ is nonstandard. We add to $\PA$ a
conjunction recording the truth values of the sentences below $p$.
Two incompatible sentences of code at least $p$ assert that the
first failure of consistency under iteration of the numeral rule
occurs by level $p$, at an odd or an even level respectively.
Either can be added while retaining consistency at every standard
level. On a countable model we construct a predicate accepting the
odd alternative. The harder task is to turn this choice into the
even one by a fixed operation that works also on uncountable models.
If the construction ran too long, it would turn the failure at a
nonstandard level into a failure of soundness at a standard level.

\section{Truth on internal syntax}\label{prelim}

We use a primitive recursive coding with proper subexpressions of
smaller code, and with the code of $\num a$ at least $a$. Use the
same numerical constructors for the two presentations, reading the
binder in one as universal and in the other as existential. Thus the
sentence test and substitution are common to both. All syntactic
computations below use fixed arithmetic graphs provably total in
$\PA$, with harmless default values on malformed inputs. Under a
truth predicate a displayed formula denotes its code. The notation
$M\models\psi(\vec a)$ refers to an externally fixed formula.

In a model of $\PA$, $\I(U)$ is equivalent to the existence of a
coded restriction of $U$ to each bounded interval. For the forward
direction use bounded induction up to $b$ to form the binary code
of the first $b$ values. The bound $2^b$ and a table of the powers
$2^i$ for $i\le b$ can be taken as parameters, using the bounded
remainder relation for entries of the table. At step $i$ add $2^i$
if $U(i)$ holds. Conversely, on a bounded interval for the induction
variable, bound all the argument terms of $U$ in a fixed bounded
formula, successively bounding the quantified variables as well.
Membership can then be replaced by an arithmetic bit test.

It follows that we can use arithmetic induction on the truth values
of any internally finite, arithmetically specified list of queries.
First take an arithmetic bound on the codes of the queries, then
use a single coded restriction. In particular, the compositional
clauses give correctness of internally finite conjunctions and
disjunctions by induction on their prefixes. A pullback along a
primitive recursive map has coded restrictions as well. So does
$\sn\cap U$, allowing us to pass from unrestricted to typed
predicates without changing the interpretation of arithmetic.

\subsection{Closure and reflection}

We give the reflection argument in the syntax used here, following
\L{}e\l{}yk's bounded closure argument
\cite[Lemma~3.2, Corollary~3.3, Theorem~3.10 and Corollary~3.16]{Lelyk}.
It is important that the closure of an open formula can be checked
with one truth query, even when it has nonstandardly many variables.

In the universal presentation define $U(F,\alpha)$ by substituting
the value numerals of a coded assignment $\alpha$ for the free
variables of $F$ and applying $U$. Assignments are restricted to the
variables in use. The clauses for these readings follow directly
from substitution, with assignment update at the binder. Thus for
each fixed standard arithmetic formula $F$, external induction on
$F$ gives $U(F,\alpha)$ exactly when $M$ satisfies $F$ at $\alpha$,
even for nonstandard values of the parameters. For a list
$x_1,\ldots,x_k$ of all free variables put
\[
 \mathop{\rm cl}(F)=\forall u\,\forall x_1<u\cdots\forall x_k<u\,F
\]
with $u$ fresh. The comparison $x<u$ abbreviates the usual fixed
arithmetic formula. Then
\begin{equation}\label{closure}
 U(\mathop{\rm cl}(F))\quad\Longleftrightarrow\quad
               U(F,\alpha)\text{ for every coded assignment }\alpha.
\end{equation}
Indeed, after fixing $u=a$, every partial assignment to the displayed
variables with values below $a$ lies in one arithmetically bounded
set of codes. Code the readings of all remaining suffixes at these
assignments. For each prefix length $j$, consider the assertion that
all assignments below $a$ on the first $j$ variables satisfy the
remaining suffix. The quantifier clause and evaluation of $x<a$
identify the assertions at $j$ and $j+1$. Arithmetic induction on the
table equates the assertions at $0$ and $k$. Every coded assignment
has a common strict bound, which proves \eqref{closure}.

Here is a derivation of $\reg$ that does not assume it in $\C$.
Fix an internal formula and two lists of closed replacements as in
regularity. At each subformula occurrence keep the replacements
whose names have not been bound on the way down to that occurrence.
For the two resulting open formulas $F',F''$ at that node, ask
whether $U(\mathop{\rm cl}(F'\leftrightarrow F''))$ holds.
By \eqref{closure} this asks for agreement under all assignments
to the remaining variables. At an equation it follows from the
arithmetic evaluation of terms. The Boolean cases preserve agreement.
At a quantifier use agreement for the child at each updated
assignment, since the bound name has been removed from both lists.
The queries for all nodes are bounded in terms of the original tree
and lists. Induction on a coded table of their answers, with children
before parents, gives agreement at the root.

Fix a Hilbert calculus for $\PA$ with open formulas, modus ponens and
generalization, with induction axioms allowing free parameters.
The same closure argument gives
\begin{equation}\label{reflection}
 \sn(w)\land \pr_{\PA}(w)\quad\Longrightarrow\quad U(w).
\end{equation}
For clarity, a line is accepted when its closure is true. Boolean
axioms hold under every assignment. Consider a legal substitution
$F(t/x)$. If $x$ is not free in $F$, nothing changes. Otherwise
an assignment $\alpha$ to the free variables of $F(t/x)$ closes
each inserted copy of $t$ to $t[\alpha]$, even when $x$ occurs
in $t$. Regularity permits us to replace this closed term by
its value numeral. This validates
universal instantiation and equality substitution. Distribution
of the universal quantifier over an implication with antecedent
independent of the bound variable follows from the update clause.
The basic arithmetic axioms follow by evaluation. For an induction
axiom and fixed values of its parameters, use the coded readings of
its matrix at $0,\ldots,b$ for any $b$. The successor instance
agrees by regularity with the instance at the successor value, so
arithmetic induction proves the asserted implication at $b$.
Modus ponens preserves validity under all assignments, and
generalization does so by the quantifier clause. Apply arithmetic
induction to the coded answers for the closures of the proof lines.
For a sentence the closure has just a vacuous outer quantifier.
The proof applies also to $D=\PA+K$ for an internally finite list
$K$ of sentences whenever $U$ accepts every entry of $K$.

\subsection{Changing the primitive quantifier}\label{dual}

A usual expansion of one quantifier in terms of the other need not
return the original code on a second translation. We use a literal
involution $d$. Write $\tau$ for the operation which interchanges
leading negation lengths $2k$ and $2k+1$, keeping the rest of the
formula fixed. Thus $\tau^2$ is the identity and $\tau$ reverses
truth by a single negation clause. With $Q$ the common binder tag,
define $d$ by
\begin{align*}
 d(s=t)&=(s=t),&d(F\land G)&=dF\land dG,\\
 d(QxF)&=\neg Qx\,\tau(dF),&
 d(\neg F)&=
 \begin{cases}
 \tau(dF)&\text{if the leading run in $F$ is even},\\
 \neg\neg\tau(dF)&\text{if it is odd}.
 \end{cases}
\end{align*}
Fix any malformed codes. These are primitive recursive instructions.
For a formula $A$ with no initial negation they give
$d(\neg^{2k+b}A)=\neg^{2k}\tau^b(dA)$ for $b=0,1$.
In particular $d$ commutes with $\tau$ and double negation.
Consequently $d^2$ at a binder cancels the outer toggle and both
toggles on the body. At an equation or conjunction the assertion
is immediate from the defining equations and the child identities.
The displayed run formula then gives $d^2=\mathrm{id}$ on all
codes by arithmetic induction. Substitution does not alter the
logical tree, so the same induction gives commutation with
simultaneous substitution and preservation of free names. All these
identities are provable in $\PA$.

If $U$ satisfies the universal clauses, $U\circ d$ satisfies the
existential ones. In the binder case its value is
$\neg\forall a\,\neg U(d(F(\num a)))$.
The reverse passage is identical with the quantifiers interchanged.
In the negation case only a toggle and possibly two negations are
needed. Regularity transfers by commutation with substitution,
typing by sentence preservation, and bounded induction by coded
restrictions. Thus pullback by $d$ identifies the typed expansions
for $\C$ and $E_1$. Together with restriction to sentences this gives,
for every arithmetic sentence $\theta$,
\begin{equation}\label{transfer}
 E_0\vdash\theta\quad\Longleftrightarrow\quad
 E_1\vdash\theta\quad\Longleftrightarrow\quad \C\vdash\theta
\end{equation}
by first-order completeness.

\section{Finite iterations of the numeral rule}\label{levels}

Until Section~\ref{program} we use the universal presentation.
We write $\exists x\,m$ for $\neg\forall x\,\neg m$.
Set $\bot=(0\ne0)$. Empty conjunctions and disjunctions start with
$0=0$ and $\bot$, respectively. An internal list $K$ of sentences
determines the ordinary proof predicate for $D=\PA+K$. A proof
specifies the index of every added axiom it uses. We need a hierarchy
above ordinary provability because an ordinary consistent list need
not admit numeral witnesses for its existential consequences.

For finite iterations of the numeral rule see Beklemishev
\cite[p.~27]{Bek}. We require an ordinary $D$-proof of the terminal
implication, as in the nested $\omega$-rule of Fern\'andez-Duque
and Joosten \cite{FDJ} (see \href{https://biblio.ugent.be/publication/8566402/file/8603894.pdf}{Section~3,
equation~(1) of the 2017 preprint}). We shall need first-order
formulas and proofs generated uniformly in the level.
Write $\inst(m,a)$ for substitution of $\num a$ into a
matrix $m$ with at most the designated variable $x$ free. Define
\begin{align*}
 P_0^D(w)&=\pr_D(w),\\
 \crit_{i,D}(w,m)&=\forall a\,P_i^D(\inst(m,a))\ \land             \pr_D\bigl(\code{(\forall x\,m(x))\to w}\bigr),\\
 P_{i+1}^D(w)&=P_i^D(w)\lor\exists m\,\crit_{i,D}(w,m),
 &\om_i(D)&=\neg P_i^D(\bot).
\end{align*}
The domain conditions on lists, sentences and matrices are included.
The quotation in the second line is a code operation on $m,w$.
Taking $m$ to be the constant matrix $w$ puts an inherited conclusion
in last-rule form. Thus $P_{i+1}^D(w)$ is equivalent to the second
disjunct alone.

More precisely, primitive recursion on $i$ produces the code of a
formula $P_i(K,w)$, and substituting $\num K,\num w$ gives a code
$\widehat P(i,K,w)$. For internal $i$ we write $U(P_i^D(w))$
for $U(\widehat P(i,K,w))$. Only at standard $i$ can we also
read $P_i^D(w)$ as a fixed arithmetic formula in $M$.
Similar conventions apply to $\crit_{i,D}$ and $\om_i(D)$.
The list is a number parameter. Its entries are not inserted as
subformulas of the proof predicate.
For a code operation $g$ with graph $G_g$, we can expand
$P_i^D(g(a))$ as $\exists y\,(G_g(a,y)\land P_i^D(y))$.
Disquotation of the fixed graph and the numeral clause leave
exactly the query at the unique value of $g(a)$, even for
nonstandard $i$.

\subsection{Proofs at internal indices}

\begin{lemma}\label{proofcodes}
There are uniformly generated $\PA$ proofs of
\begin{align}
 P_i^{D+v}(w)&\leftrightarrow P_i^D(v\to w),\label{ded}\\
 P_i^D(P_i^D(\bot)\to\bot)&\to P_i^D(\bot),\label{lob}\\
 \om_i(D)&\to P_{i+1}^D(\om_i(D)),\label{step}\\
 \om_j(D)&\to\bigwedge_{i\le j}\om_i(D).\label{low}
\end{align}
The same holds for closure of $P_i^D$ under conjunction, modus
ponens and ordinary provable consequence. When a formula occurs as
an argument of $P$, its code with numerical parameters inserted is
meant. For each displayed conclusion with code generator $a(i,\vec u)$,
there is a primitive recursive $d$ such that
\[
 \PA\vdash\forall i\,\forall\vec u\,
 \bigl(\mathsf{Dom}(i,\vec u)\to
 \mathsf{Proof}_{\PA}(d(i,\vec u),a(i,\vec u))\bigr),
\]
where $\mathsf{Dom}$ checks the indicated syntactic conditions.
\end{lemma}

\begin{proof}
We describe the proof constructions. With a list variable $K$,
the ordinary proof transformations concatenate proofs, append
inferences and replace uses of a discharged axiom. Induction on
the lines verifies the transformed proof predicate in $\PA$.
In particular, if every entry of a new list has a proof from
another list, arithmetic induction on the length of the initial
segment collects these proofs into one coded list. Replacing appeals
to the entries by the corresponding proofs transfers ordinary
proofs to the latter theory. This transfer extends from $P_i$ to
$P_{i+1}$ by keeping the last matrix, transferring the premises at
level $i$ and rewriting the ordinary terminal proof.

At level zero \eqref{ded} is the deduction theorem for a closed
hypothesis. At a successor step, to discharge $v$ replace $m(x)$ by
$v\to m(x)$. Use the preceding deduction implication on its numeral
premises. The terminal proof with $v$ discharged gives the required
consequence of $\forall x(v\to m(x))$, since $v$ is closed.
In the reverse direction keep the matrix, transfer the numeral
premises to $D+v$, and use $v$ in the terminal proof.
For conjunction, put both premises in last-rule form with matrices
$m,n$. Take $m(x)\land n(x)$ as the new matrix, using the preceding
conjunction implication for each numeral premise. The ordinary
terminal proof projects both universal sentences and applies the
two original implications. A further ordinary inference gives any
ordinary consequence, in particular modus ponens. The level-zero
constructions are ordinary proof concatenations. Finally, the first
disjunct of $P_{i+1}$ gives monotonicity in the index. Chaining
these inclusions and conjoining their contrapositives gives
\eqref{low}.

The next two constructions require a uniform version of arithmetical
completeness for $P_i$. We generate at the same time a prenex
$\Sigma_{2i+1}$ equivalent of $P_i$ and the proof of equivalence.
At zero use the existential representation of the proof test. A new
matrix code followed by the universal premise adds at most two blocks,
since the graph of each primitive recursive code operation has
provably equivalent existential and universal representations.
For example an occurrence $P_i(g(a))$ under a universal quantifier
can be written $\forall y(G_g(a,y)\to P_i(y))$ with $G_g$ existential.
Writing $G_g(a,y)$ as $\exists z\,\delta(a,y,z)$ with $\delta$
bounded puts $\forall y\,\forall z$ in the same block as $\forall a$.
Pull quantifiers past conjunctions and disjunctions after making
the bound names fresh, merging adjacent like blocks and padding
shorter prefixes. The proof of each conversion uses the corresponding
first-order equivalence. To use one variable per block, code a tuple
by nested Cantor pairs. Its coordinates and intermediate projections
can all be quantified below the tuple code plus one in the matrix.

For a given prenex $\Sigma_{2i+1}$ formula $F$ the construction gives
a proof of
\begin{equation}\label{completeness}
 F(\vec x)\ \longrightarrow\ P_i^D(\code{F(\dot{\vec x})}),
\end{equation}
where the dots denote insertion of the value numerals. At level zero
generate the two implications for a bounded matrix and its negation
by recursion on the matrix. An equation uses evaluation proofs for
both terms. The Boolean steps combine proofs by the corresponding
propositional rules. For a bounded universal, one counterinstance
proves its negation. For the positive implication, induction up to
the bound collects proofs of all instances into one coded list.
The ordinary proof projecting the alternatives
$x<\num b\to\bigvee_{j<b}x=\num j$ is obtained by adjoining the
last case at each successor. It combines the list into a proof of the
bounded universal. The bounded existential is dual. A witness for
the outer unbounded existential now gives \eqref{completeness} at
level zero.

For the successor construction write
$F=\exists a\,\forall b\,G(a,b,\vec x)$ with $G$ of the preceding
complexity. Given $a$, the preceding proof gives the numeral
premises for the matrix $G(\num a,b,\num{\vec x})$. Apply the rule
once, using existential introduction as terminal implication.
For a prenex equivalent of a given formula the proof of equivalence
transfers \eqref{completeness} back to that formula by ordinary
consequence. Applied to $P_i$ this gives positive introspection.
Applied at level $i+1$ to the $\Pi_{2i+1}$ formula $\om_i(D)$
after padding, it gives \eqref{step}.

For \eqref{lob} abbreviate $P_i^D$ by $\Box$. Use the diagonal
sentence $L\leftrightarrow(\Box L\to\bot)$, where the equivalence
is provable in $\PA$. Explicitly, apply the formula
$y\mapsto(\Box y\to\bot)$ to the graph of the operation which
substitutes the numeral of a formula's own code for its free
variable, and instantiate the resulting formula at its own code.
The proof uses totality and functionality of this substitution
and its computation on the indicated input. Necessitating the
forward implication, distributing $\Box$ and using
$\Box L\to\Box\Box L$ yields $\Box L\to\Box\bot$.
The reverse diagonal implication thus gives
$(\Box\bot\to\bot)\to L$. Necessitate and distribute again to
obtain $\Box(\Box\bot\to\bot)\to\Box L$, as required.

For the uniform assertion, the recursion keeps the proofs of the
closure and deduction formulas with the list and code variables
universally quantified, the prenex equivalence, and the indicated
instances of \eqref{completeness}. Each successor operation
substitutes earlier derivations into the fixed logical inferences
just described. The recursion for \eqref{completeness} descends
through the given prefix and then the bounded matrix. The induction
used to collect instance proofs is an arithmetic induction axiom
formed from that matrix's proof predicate. No evaluation of the
matrix is required to write this axiom. Substitution, renaming,
inserting the numerical parameters and checking the last line are
primitive recursive. Arithmetic induction on the constructors and
the index verifies that each resulting list is a proof with the
specified last line. In particular \eqref{reflection} applies to
these proofs even at nonstandard indices.
\end{proof}

\subsection{Signing a finite list}

A table $v$ assigns a sign to every sentence code at most $b$ and
a witness $a$ to every positively signed sentence of the form
$\exists x\,m(x)$, literally $\neg\forall x\,\neg m(x)$.
The commitment associated to this witness is $m(\num a)$.
Nonsentence bits are zero and witnesses
are listed in order of the corresponding codes. Write
$\mathsf{Valid}(b,v)$ for this format condition, and $K(b,v)$
for $K$ with the signed sentences and witness commitments appended.
Define
\[
 \Theta_j(K,b,v)=\mathsf{Valid}(b,v)\land
                    \bigwedge_{i\le j}\om_i(\PA+K(b,v)).
\]
The update of $K$ uses its fixed arithmetic graph.

\begin{lemma}\label{choice}
Uniformly in $a$, $\PA$ verifies proofs of
\[
 \om_{a+1}(\PA+K)\ \longrightarrow\ \exists v\,\Theta_a(K,b,v).
\]
\end{lemma}
\begin{proof}
Decide all the signs first, retaining $\om_{a+1}$. If both signs
of $u$ destroy it, \eqref{ded} and Boolean closure give
$P_{a+1}^{D'}(u)$ and $P_{a+1}^{D'}(\neg u)$, where $D'$ is the
theory before the choice. This contradicts $\om_{a+1}(D')$.
Induction on the codes through $b$, for the arithmetic formula
asserting the existence of a list with the prescribed decisions and
consistency, gives the signed list.

Let $D'$ now denote the theory after signing. List the positive
existential sentences as $\exists x\,m_j(x)$ for $j<l$.
We give all $l$ of them their witnesses at a cost of one level.
Generate the
formula
\[
 W(t)=\mathsf{Tuple}_l(t)\land
              \bigwedge_{j<l}\exists y\,
                 (\mathsf{Entry}(t,\num j,y)\land m_j(y)).
\]
Here and below, variables for the tuple and projections are chosen
fresh. If a matrix must be renamed, successive changes of bound
names carry proofs of equivalence by the quantifier rules.
Arithmetic induction verifies the list of changes, so we can always
return to the original instance codes. To obtain a
$D'$-proof of $\exists t\,W(t)$, begin with the empty tuple and
use each new existential together with the proof for the preceding
tuple. Append its witness and apply the equations for the old and
new projections. Induction on the length of the list verifies the
codes of these proofs. For a particular well-formed tuple $t$,
evaluation of its projections gives proofs of the equivalence
of $W(\num t)$ with the conjunction of the indicated numeral
instances.

If adjoining the witness instances always destroys $\om_a$, so
does adjoining $W(\num t)$ for any well-formed $t$, by the transfer
of proofs in Lemma~\ref{proofcodes}. Thus \eqref{ded} yields
$P_a^{D'}(\neg W(\num t))$ for every such $t$. For ill-formed
$t$ the format conjunct gives the ordinary refutation already.
The last-rule matrix $\neg W$ now gives $P_{a+1}^{D'}(\bot)$,
since $D'$ proves $\exists t\,W(t)$. The surviving tuple supplies
$v$ and \eqref{low} gives the required conjunction. For $l=0$
there are no witness commitments. All uses of induction here are
on arithmetic formulas generated for the specified index, with
$K,b$ as parameters. The proof checks for the signing recursion and
the two tuple constructions therefore give the same uniformity as
in Lemma~\ref{proofcodes}.
\end{proof}

\section{Two incompatible extensions}\label{parity}

Let $(M,V)\models\C$. For $p\in M$ let $z<2^p$ code the true
sentences below $p$, with nonsentence bits zero. We call a table
with these zero bits \emph{canonical}, whether or not its sentence
bits are correct. For each canonical $z$, $L_z$ is the conjunction
of the signed sentences below $p$ in order of their codes. The
bounded table argument shows that exactly one $L_z$ is $V$-true.
With this $z$, write $D=\PA+L_z$ and put
\[
 q_i=P_i^D(\bot),\qquad H_j=q_j\land\bigwedge_{i<j}\neg q_i,
 \qquad \sigma_k(p,z)=
    \left(\bigvee_{\substack{j\le p\\j\equiv k\ (2)}}H_j\right)
                      \land(\num p=\num p)\quad(k=0,1).
\]
The two sentences express opposite parities of the first failure of
consistency. Their last conjunct ensures a code at least $p$,
and an internal propositional proof shows their incompatibility.

For every standard $n$ and every internal sentence $w$,
\begin{equation}\label{sound}
 V(P_n^D(w))\quad\Longrightarrow\quad V(w).
\end{equation}
At zero use \eqref{reflection} with the true extra axiom $L_z$.
For a successor use last-rule form. The induction hypothesis on the
numeral premises and the quantifier clause give the antecedent of
the terminal implication, which is $V$-true by reflection.
This external induction has standard length. The code parameters
of the matrix and the conclusion are arbitrary elements of $M$.
Throughout, regularity permits us to replace parameter terms by
value numerals. When bound names have to be changed, we use
\eqref{reflection} on the equivalence proofs described in
Lemma~\ref{choice}.

Here is the reason for using parity. For any $0<r\le p$ with
$V(\om_r(D))$ we have
\begin{equation}\label{move}
 V(\om_r(D+\sigma_{r\bmod 2})).
\end{equation}
First $V(\om_r(D+q_r))$. Otherwise \eqref{ded} gives
$V(P_r^D(q_r\to\bot))$ and \eqref{lob} gives $V(q_r)$,
a contradiction. Also $V(\om_{r-1}(D))$ by \eqref{low}, so
\eqref{step} gives $V(P_r^D(\om_{r-1}(D)))$.
Apply the ordinary proof of \eqref{low} inside $P_r^D$ to obtain
the level-$r$ consequence $\bigwedge_{i<r}\neg q_i$.
This remains a consequence over $D+q_r$. Adjoining a consequence
at level $r$ preserves consistency at that level by \eqref{ded}
and modus ponens. We have therefore obtained consistency at level
$r$ with $H_r$ added, which implies \eqref{move} since $H_r$
proves the indicated disjunction and the equality.

In particular, if $V(\sigma_1)$, the least $h\le p$ with $V(q_h)$
exists by the coded table of these queries, is odd, and is nonstandard
by \eqref{sound}. The preceding even level $h-1$ gives
\begin{equation}\label{init}
 V(\om_{h-1}(\PA+K_0)),\qquad K_0=(L_z,\sigma_0).
\end{equation}
This will be the starting point for a uniform change of predicate.
First we show that the odd alternative can indeed occur.

\begin{lemma}\label{exists}
Suppose $M$ is countable, $(M,V)\models\C$ and $p$ is nonstandard.
For the table $z$ of $V$ below $p$, there is a predicate $U$ on
$M$ with $(M,U)\models\C$, $U(L_z)$ and $U(\sigma_1(p,z))$.
\end{lemma}
\begin{proof}
For each standard $n$ choose a standard odd $r>n$. By
\eqref{sound}, \eqref{move} and \eqref{low},
$V(\om_n(D+\sigma_1))$. Hence $M\models\om_n(D+\sigma_1)$
by disquotation of the fixed standard template with the list code
as a numerical parameter. The choice of $r$ depends on $n$.

Consider any internal $K$ with $M\models\om_n(\PA+K)$ for every
standard $n$, and fix a bound $b$. We need a \emph{single} extension
$K(b,v)$ with this same property. For every standard $n$,
Lemma~\ref{choice} and disquotation give
$V(\exists v\,\Theta_n(K,b,v))$. Code the answers to these
queries for indices $j\le p$. The greatest index with a positive
answer is nonstandard, since every standard index works. The numeral
clause at this index gives one $v$. Each standard conjunct is
$V$-true by conjunction correctness and so holds in $M$ by
disquotation. This proves the assertion about the extended list.

Start with $(L_z,\sigma_1)$ and repeat along an external increasing
sequence cofinal in the countable $M$. At each step use $V$ for
the preceding argument and retain every earlier commitment. The
resulting signs define $U$, taken false off sentences. Here are the
details that will also be used for the uniform construction. Each
later list is ordinarily consistent in $M$ by its level-zero
condition. Any conflicting decisions would refute this in a
common later list. The decisions respect closed equations by the
internal proofs evaluating their terms, and the Boolean operations
by the corresponding propositional proofs. A positive universal
forces every numeral instance by ordinary instantiation. If
$\forall x\,m$ has negative sign, wait until a table decides
$\exists x\,\neg m$, whose code may be larger. Its sign must be
positive, since ordinary logic proves it from $\neg\forall x\,m$.
Its witness commits the list to $\neg m(\num a)$ for some $a$,
so the instance $m(\num a)$ must receive negative sign.
Each comparison uses one list containing both commitments.
The cofinal tables code $U$ on every bounded interval, so $(M,U)$
satisfies bounded induction and hence all of $\C$. Each original
commitment is true by consistency with its eventual sign.
In particular $U(L_z)$ fixes the initial segment, so $\sigma_1$
is computed from $U$'s own table.
\end{proof}

\section{A uniform change of predicate}\label{history}

Now let $(M,U)\models\C$ be arbitrary. Suppose $z$ is its table
below $p$ and $U(\sigma_1(p,z))$. Keep the notation $h,D,K_0$
from \eqref{init}, using $U$ in place of $V$. We construct on $M$
a predicate accepting $L_z$ and $\sigma_0$.

The external cofinal sequence in Lemma~\ref{exists} is unavailable
for a uniform syntactic definition. Instead, for each input $s\ge p$
we will describe by one formula an internally finite sequence of
choices ending in a table that decides $s$. Each choice may cost a
level of consistency. If the sequence became too long, the same
bounds that govern the construction would let us reduce the failure
of soundness at $h$ to one at a standard level.

\subsection{Choices and bounds}

At a state $(K,b)$ ask for
\[
                U(\exists v\,\Theta_j(K,b,v))\qquad (j\le p).
\]
These answers form a coded initial segment by conjunction
correctness. If no answer is positive, the choice fails. Otherwise
take the greatest successful $J$ and the least $v$ with
$U(\Theta_J(K,b,v))$. To see that this minimum exists, take any
witness by the numeral clause, code the readings up to that witness
and take the first positive entry. The next list is $K'=K(b,v)$.
The initial bound is
\[
 b_0=1+\max(p,z,K_0,\sigma_0,\sigma_1).
\]

To choose the next bound we first describe the sentences needed for
the descent. Consider triples with
\begin{equation}\label{bad}
       i\ge1,\qquad \neg U(w),\qquad U(\crit_{i-1,D}(w,m)).
\end{equation}
Here $w$ is a sentence and $m$ a matrix of the indicated kind.
The ordinary terminal implication is $U$-true by reflection for $D$.
Its antecedent must therefore be false, so for some $a$ we have
$\neg U(m(\num a))$. Simultaneously
$U(P_{i-1}^D(\inst(m,a)))$ by the universal premise.
For $i\ge2$, last-rule form supplies a new matrix $m'$
giving \eqref{bad} at $i-1$ and $w'=\inst(m,a)$.

The two witnesses $a,m'$ can be obtained from one existential
sentence $G_i(w,m)$. Suppressing its parameters $p,z$, write it as
\begin{align*}
 \exists y\,\exists a\,\exists m'\,\exists w'\,\bigl(
     &y=\langle a,m'\rangle\land w'=\inst(m,a)\\
     &{}\land\neg m(a)\land\crit_{i-2,D}(w',m')\bigr).
\end{align*}
Here $m(a)$ denotes the matrix itself with its free variable bound
by the displayed quantifier, whereas $m$ in $\inst(m,a)$ is its
numerical code. Use the designated variable for $a$ and fresh
variables elsewhere. The pairing and instance equations use their
fixed graphs. The preceding argument gives $U(G_i(w,m))$, and
every true numeral witness $y$ gives a next triple. Indeed, the
quantifier and Boolean clauses read the displayed outer formula,
and the graph equations uniquely determine the two projections
and the new conclusion. The initial sentence is
$F_i=\exists m\,\crit_{i-1,D}(\bot,m)$. We have $U(F_h)$ by
$U(q_h)$ and last-rule form.

Fix a primitive recursive bound $B(t)$ as follows. Take the maximum
of $t$ and the following outputs for all
$p,z,i,w,m,y\le t$, with default zero for inapplicable cases.
\begin{itemize}
\item[$\bullet$] Include the codes of $F_i$ and $G_i(w,m)$.
\item[$\bullet$] Decode $y=\langle a,m'\rangle$ and form
$w'=\inst(m,a)$. Include $a,m',w'$ and, if $i\ge3$, the code of
$G_{i-1}(w',m')$.
\end{itemize}
The second instruction matters because the new sentence code $w'$
may itself exceed $t$. Neither sentence generator uses $B$.

Let $g_U(b)$ be the least common witness bound for the $U$-true
existential sentences of code at most $b$. This means that each has
at least one true numeral instance with witness at most $g_U(b)$.
Code the list using a restriction of $U$. The tuple proof in
Lemma~\ref{choice}, now applied to this true list, gives a
$U$-true tuple-existence sentence by reflection. The numeral clause
gives one tuple and the projection proofs give all the required
instances. This yields some bound $d$. Code the readings of every
candidate instance with witness at most $d$, and choose the least
successful common bound on this table. For an empty list use $0$.

Set
\begin{equation}\label{growth}
 b'=1+\max\bigl(b,v,K',B(\max(b,g_U(b)))\bigr).
\end{equation}
Thus, once $F_h$ is in range, the next bound includes a last matrix
and the code of the first $G_h$. Once $G_i(w,m)$ and its parameters
are in range, the next bound includes a new triple and its next
query whenever needed. A history uses \eqref{growth} only when
the current table does not yet cover the input. The proof
would also allow the maximum to include the entries of $v$ and
the binary code for the source answers through $b$. Both are
available at this state.

\subsection{The induction needed for histories}\label{partial}

For input $s\ge p$, a history starts at $(K_0,b_0)$ and records
the successive states, choices and bounds just specified. At the
first state with $b\ge s$ it selects a table and stops, without
computing a further bound. For the existence argument allow also
a stop at the first failed choice. A \emph{positive history} ends
successfully with a positive sign for $s$. The requirements are
expressible by a fixed first-order formula with a predicate for
the source readings. In particular, selecting $J$ uses a bounded
list of queries about existence, and testing the least $v$ checks
all smaller candidates. A test of $g_U(b)$ uses only the sentences
through $b$ and numeral instances of their matrices. Nonsentence
positions have bit zero and require no truth query.

Existence of a code for a partial history uses an unbounded
quantifier in the language with truth. Its induction axiom is not
an instance of the bounded scheme. We obtain the necessary induction
for another predicate agreeing with $U$ on all the queries involved.
We adapt Wcis\l{}o's argument for induction with a restricted
satisfaction predicate \cite[Theorem~3.19]{Lelyk} (see also
\cite{WL}). The restriction by logical depth used here appears in
\cite[Section~4, pp.~15--17 of the preprint]{LWLocal}.

Let $d_0(j)$ be the greater of the logical depths of the expanded
templates $\Theta_j$ and $\exists v\,\Theta_j$, with their
numerical arguments free. An equation has depth zero. The bound
\[
 R(s)=1+\max\bigl(\{s\}\cup\{d_0(j):j\le s\}\bigr)
\]
is primitive recursive. It applies to every candidate history
having the required format. Indeed, $j\le p\le s$, and inserting
numerals changes no logical depth. All other source readings concern
growth at $b<s$, where the original sentence has depth at most
$b$ and substitution in a matrix does not increase depth. At a
terminal bound possibly much larger than $s$ we use only the
choice templates.

There is a primitive recursive family of arithmetic formulas
$C_c(w)$, false outside the sentences of depth at most $c$,
such that for some primitive recursive $d_1$,
\begin{equation}\label{sat}
 \PA\vdash
 \sn(w)\land\operatorname{dp}(w)\le c\ \to \mathsf{Proof}_{\PA}\bigl(d_1(c,w),
        \code{C_c(\num w)\leftrightarrow w}\bigr).
\end{equation}
Here the quotation forms a biconditional with the sentence coded
by $w$ as its right side. We include the proof construction.

Generate $\mathsf{Sat}_c(F,\alpha)$ for assignments on exactly the
free variables of $F$. At depth zero require an equation, a legal
assignment, and equality of the two evaluated terms. At depth
$c+1$ first check formula syntax, the depth bound and the assignment.
Keep the equation clause and use
\[
 \neg\mathsf{Sat}_c(G,\alpha|_G),\qquad
 \mathsf{Sat}_c(G,\alpha|_G)\land\mathsf{Sat}_c(H,\alpha|_H),
 \qquad \forall a\,\mathsf{Sat}_c(G,\alpha[x\mapsto a]|_G)
\]
for negation, conjunction and universal quantification. Child
codes, restriction and update are represented by their fixed
arithmetic graphs with fresh bound variables. Set $C_c$ to be the
sentence case with empty assignment. This is a recursion producing
formulas of varying depth.

The proof invariant for $F$ is the universal closure of the
equivalence between $F$ with its variables free and
$\mathsf{Sat}_c$ at its code and the assignment of those values.
Use a graph for the tuple of values. For equations generate the
evaluation proof by recursion on the terms. At a Boolean node append
the corresponding logical inferences to the child proofs at the
preceding depth, using the equations for assignment restriction.
At a binder the update equations identify the child's tuple with
the restriction of the extended assignment. Quantify the child
equivalence in the updated coordinate. A vacuous binder simply
discards that coordinate. The syntax and domain checks have
their computation proofs. An equation uses the same clause at
every depth. This yields primitive recursive instructions on the
depth and tree, and arithmetic induction checks their proof lines
and conclusion, giving \eqref{sat}.

For each $c\in M$ put
\[
                   Z_c(w)=U(C_c(\num w)).
\]
By \eqref{reflection} and \eqref{sat}, $Z_c(w)$ agrees with $U(w)$
on the indicated sentences. Moreover $(M,Z_c)$ satisfies full
induction. To see this, take a fixed standard induction axiom
in the language with a predicate and replace the predicate by
the internal formula $C_c$, avoiding capture. The result is an
internal arithmetic induction axiom, hence $U$-true by reflection.
External induction on the fixed outer formula reads this as the
induction axiom for $Z_c$. At a predicate occurrence with argument
term $t$, regularity replaces the closed instance of $t$ by its
value numeral inside $C_c$. This reasoning applies to each standard
induction formula and to all values of its parameters.

For a fixed $s$ use full induction in $(M,Z_{R(s)})$ on the
existence of a coded partial history, allowing an earlier stop.
At each continuing state the choices and bounds exist as proved
above or the choice fails. Append the determined data. Since
the bounds increase strictly, the history stops within $s+1$
states. All its tests have the same answers with $U$, even for
the other candidates considered in taking minima.
Histories for different inputs follow identical choices for as
long as both continue. Otherwise the first difference of the coded
records would give distinct greatest indices, least witnesses or
growth values for the same preceding data. At a terminal state
the choice itself is still the same.

\subsection{Why a choice cannot fail}

\begin{lemma}\label{coverage}
For every $s\ge p$ there is a successful history covering $s$.
\end{lemma}
\begin{proof}
If a choice fails at $(K,b)$, Lemma~\ref{choice} at $a=0$ implies
$\neg U(\om_1(\PA+K))$. By \eqref{init} and \eqref{low} this is
not the initial state. The previous choice must have had $J=0$,
since otherwise its true conjunction gives $U(\om_1(\PA+K))$.

Along the given history, up to every state $n\le h-2$ that occurs,
\begin{equation}\label{budget}
                 U(\om_{h-1-n}(\PA+K_n)).
\end{equation}
This starts at \eqref{init}. If the current subscript is $a+1$,
Lemma~\ref{choice} and reflection give
$U(\exists v\,\Theta_a(K_n,b_n,v))$. Thus $J\ge a$, and
projection of the true conjunction for the selected $v$ gives
\eqref{budget} at the next state. This is arithmetic induction
on bit tests. For the given coded history, bound all the queries
just used for its states, choices and indices up to $p$, and first
take the corresponding coded restriction of $U$. In particular
a choice with $J=0$ cannot occur before state $h-2$.

Suppose the history reaches $b_{h-2}$. The code of $F_h$ is below
$b_1$ by \eqref{growth}, since $p,z,h\le b_0$. Take a true
witness $m\le g_U(b_1)$. At state $2$ we therefore have a triple
$(h,\bot,m)$ satisfying \eqref{bad}, with its entries and the
code of $G_h(\bot,m)$ below $b_2$. If at state $j$ we have such
a triple of level $i=h-(j-2)$, use a true witness
$y\le g_U(b_j)$ to $G_i(w,m)$. The definition of $B$ and
\eqref{growth} put the entries of the next triple and its query
below $b_{j+1}$. This lowers $i$ by one.

To justify the descent at nonstandard length, bound the given
history, including its parameters, by $c$. For $j<h-2$, all witnesses
used in the transition are below $b_{j+1}\le c$. Take a primitive
recursive bound on the codes of \eqref{bad}, the two kinds of
existential queries and their numeral instances, by maximizing
the code constructors over parameters at most $c$. Code $U$ once
up to that bound. Searching this table for the least qualifying
witness at each step is now arithmetic. Induction in $M$ produces
a coded sequence satisfying the stated invariant at every
$2\le j\le h-2$, since the one-step argument proves its successor
implication for all the entries in range. The last triple has level
$h-((h-2)-2)=4$. It gives $U(P_4^D(w))$ and $\neg U(w)$,
contrary to \eqref{sound}. Thus no history reaches the required
state, excluding a zero choice and therefore any failure.
\end{proof}

The cofinally covering tables define a predicate $S$ on $M$.
Two tables are compatible because the later list retains the earlier
commitments and every chosen table leaves a list satisfying
$U(\om_0)$. By disquotation of this standard template the list
is ordinarily consistent in $M$. The argument at the end of
Lemma~\ref{exists} gives $(M,S)\models\C$. Its initial commitments
give $S(L_z)$ and $S(\sigma_0)$, hence $\neg S(\sigma_1)$.

\section{The program and the proof of the criterion}\label{program}

We can now define the code transformation independently of the model.
First work in the universal grammar. On a sentence code $s$ search
for a hit of $f$ among $0,\ldots,s$, including $s$ itself. If there
is none, put $\eta_f(s)=s$. Otherwise let $p$ be the least hit.
For each canonical $z<2^p$, form the arithmetic sentence
$B_{p,z}(s)$ obtained from the positive-history formula of
Section~\ref{partial} by replacing the source predicate by
$C_{R(s)}$ and inserting the numerical parameters. Set
\begin{equation}\label{eta}
 \eta_f(s)=\bigvee_z\left[L_z\land
 \bigl((\sigma_1(p,z)\land B_{p,z}(s))\lor
       (\neg\sigma_1(p,z)\land s)\bigr)\right].
\end{equation}
On nonsentences take the identity. Formula generation, including
the bounded iteration over tables, is primitive recursive. In
particular, the program writes a formula describing histories.
It has no need to find a history or decide any truth query.
The construction proves sentence preservation in $\PA$.

Let $(M,U)\models\C$. If there is a hit in $M$, its minimum $p$
is the same for every active input. Conjunction and disjunction
correctness in \eqref{eta} select precisely the true $L_z$.
If $U$ rejects the corresponding $\sigma_1$, the predicate is
unchanged. This always happens if $p$ is standard by
\eqref{sound}. If $U$ accepts $\sigma_1$, then $U(B_{p,z}(s))$
is equivalent to the existence of a positive history. Indeed,
the substitution argument for $Z_c$
reads the fixed outer formula in $(M,Z_{R(s)})$, and all its
queries agree there with $U$. Lemma~\ref{coverage} and compatibility
now give $U^{\eta_f}=S$ at every sentence of code at least $p$.
Below $p$ they agree since $S(L_z)$. The same initial segment and
the same least hit are therefore used on $S$, which rejects
$\sigma_1$. Including the case of no hit, we have proved
\begin{equation}\label{stable}
 (M,U^{\eta_f})\models\C,\qquad
                   (U^{\eta_f})^{\eta_f}=U^{\eta_f}.
\end{equation}

To make the operation itself idempotent put
$J_f(t)=\eta_f(t)\land(\num t=\num t)$ for sentence codes $t$.
The exact range is primitive recursively decidable. Parse the
right conjunct for two identical canonical numerals, recover $t$,
check $\sn(t)$, then recompute and compare the entire code.
Define $r_f$ to fix nonsentences, inputs without a hit at or
below them, and every member of this range. On all other inputs
put $r_f(s)=J_f(s)$. Every changed output lies in the fixed range,
so $\PA$ proves $r_f^2=r_f$.

Write $S=U^{\eta_f}$. For every tag we have
\[
 U(J_f(t))\ \leftrightarrow\ U(\eta_f(t))\ \leftrightarrow\
 S(t)\ \leftrightarrow\ S(\eta_f(t))\ \leftrightarrow\ S(J_f(t))
\]
by \eqref{stable}. On every other input the definition gives the
same agreement of $U^{r_f}$ with $S$. This also proves preservation for
unrestricted universal truth. First trim the source to sentences.
Both operations preserve sentence codes, so the readings on sentences
are unaffected by trimming. On nonsentences the original values
are retained, and bounded induction follows by combining the two
coded restrictions on each interval.

Return to the primitive existential grammar and define
\[
                         \rho_f=d\circ r_f\circ d.
\]
The involution of Section~\ref{dual} gives all the syntactic
properties in Theorem~\ref{main}(i), including $\PA$-provable
idempotence. Graph totality and functionality follow from the
primitive recursions. Pulling the source predicate back by $d$,
then by $r_f$, and again by $d$ gives model preservation for
each $E_\eps$. Replacing $T(t)$ by
$\exists y(\mathsf{Graph}_{\rho_f}(t,y)\land T(y))$ with
capture avoided has exactly this semantic effect. Soundness
and completeness therefore give the assertion on theorems.

\begin{proof}[Proof of Theorem~\ref{main}(ii)--(iv)]
Assume $\N\models N_f$. On a standard input the bounded search
for $r_f$ fails in every model of $\PA$, by the computation proofs
for the finitely many standard arguments. As $d$ takes standard
codes to standard codes and $d^2=\mathrm{id}$, $\rho_f$ fixes
every standard number there.

If $M\models N_f$, the search fails everywhere, so $\rho_f$ is
the identity in $M$. A separating predicate therefore requires
a hit, and by pullback under $d$ its existence also gives a
$\C$ expansion. Conversely, let $M$ be countable with such an
expansion and a hit. Its least hit $p$ is nonstandard. By
Lemma~\ref{exists} there is a universal truth predicate $U$
accepting $\sigma_1(p,z)$ for its own prefix $z$. Its $r_f$-image
rejects that sentence by \eqref{stable} and the tag argument.
Hence $U\circ d$ separates at $e=d(\sigma_1(p,z))$.
This code exceeds every standard numeral, since otherwise it
would be standard and fixed. This proves (ii).

For (iii), $N_f$ implies rigidity in every model.
If $E_\eps\nvdash N_f$, the countable model theorem gives a
countable model of $E_\eps+\neg N_f$. Its reduct admits a
$\C$ expansion by Section~\ref{dual}. By (ii) a separating
predicate exists on this very reduct. It refutes rigidity for
both typing conventions. This proves (iii), and with
\eqref{transfer} proves (iv) in both directions.
\end{proof}

\section{Arithmetic consequences and examples}\label{applications}

\begin{corollary}\label{arith}
Assume $\N\models N_f$ and write $R=R_{\rho_f}$. For either
$E=E_\eps$ and every set $\Gamma$ of arithmetic sentences,
\[
          E+\Gamma\vdash R\quad\Longleftrightarrow\quad
          E+\Gamma\vdash N_f.
\]
The arithmetic consequences of $E+R$ are those of $E$, and
the arithmetic consequences of $E+\neg R$ are those of
$E+\neg N_f$. Moreover,
\[
           E\vdash(R\leftrightarrow N_f)
               \quad\Longleftrightarrow\quad E\vdash N_f.
\]
\end{corollary}
\begin{proof}
If $E+\Gamma\nvdash N_f$, take a countable model of
$E+\Gamma+\neg N_f$. The change of predicate in the proof of
\textup{(iii)} refutes $R$ and preserves every member of $\Gamma$
on the same arithmetic structure. No enumeration of $\Gamma$ is
needed. The converse follows since $N_f$ implies $R$ in every model.
For any arithmetic sentence $\theta$, classical deduction and the
case $\Gamma=\{\neg\theta\}$ give
\begin{align*}
 E+\neg R\vdash\theta
   &\quad\Longleftrightarrow\quad E+\neg\theta\vdash R\\
   &\quad\Longleftrightarrow\quad E+\neg\theta\vdash N_f\\
   &\quad\Longleftrightarrow\quad E+\neg N_f\vdash\theta.
\end{align*}
For the positive extension, every $(M,U)\models E$ gives
$(M,U^{\rho_f})\models E+R$ by idempotence. This proves arithmetic
conservativity. If $E$ proves $R\to N_f$, then $E+R$ proves
$N_f$, so $E$ proves it too. Conversely, if $E$ proves $N_f$,
then it also proves $R$ by \textup{(iii)}, hence their biconditional.
\end{proof}

The standard-input assumption cannot simply be dropped. For the
constant test $f=1$ the least hit is always $0$. The odd alternative
is false, so the transformation preserves the truth value of every
sentence although $N_f$ is false. More generally any standard hit
forces a standard least hit and hence provable rigidity by
\eqref{sound}. Hence, among \emph{all} tests in this construction,
the full counterexamples are exactly those for which $N_f$ is
true in $\N$ and unprovable in $\C$.

\subsection{A test for a proof of a G\"odel sentence}

\begin{corollary}\label{godel}
There is a single parameter-free primitive recursive program $\rho$
satisfying all the counterexample requirements of
Theorem~\ref{main}(iv).
\end{corollary}
\begin{proof}
Take $B=\C$, or any recursively axiomatized theory in the expanded
language containing all theorems of $\C$ and true in the standard model
with its ordinary truth predicate. Use a proof checker carrying
witnesses for axiom enumeration. For an arithmetic code $x$ let
$\iota(x)$ be its code in the expanded language. Diagonalization
as in Lemma~\ref{proofcodes} gives an arithmetic sentence $G$ with
\[
              \PA\vdash G\leftrightarrow
                       \neg\pr_B(\iota(\code G)).
\]
Let $f$ test whether its input codes a witnessed $B$-proof of
$\iota(\code G)$. Then $\PA\vdash N_f\leftrightarrow G$.
A standard proof would make $G$ true by soundness in the standard
expansion and false by the displayed equivalence. Hence there is
no standard hit. If $\C$ proved $N_f$, then $B$ would prove $G$,
which we have just excluded. Apply Theorem~\ref{main}(iv).
\end{proof}

The proof test concerns the expanded language. By comparison,
a test for an ordinary $\PA$-proof of contradiction has no standard
hit either, but \eqref{reflection} gives $\C\vdash\cn(\PA)$.
Thus nonprovability of the no-hit sentence in $\PA$ alone would
not suffice. Indeed, if $\PA$ proved its consistency, ordinary
necessitation and \eqref{lob} at level zero would yield
$\PA\vdash\pr_{\PA}(\bot)$, contrary to the standard model.

\subsection{A test using only theories of arithmetic}

\begin{corollary}\label{omega}
Take $A_0=\PA$, $A_{n+1}=A_n+\rf(A_n)$ with full uniform
arithmetical reflection, and $A_\omega=\bigcup_{n<\omega}A_n$.
For the witnessed contradiction test of this progression,
$\rho_f$ has the same counterexample properties.
\end{corollary}
\begin{proof}
Use the arithmetic coding of \cite[Section~2.1]{Lelyk} and form
each reflection scheme as in \cite[Section~2.5, p.~752]{Lelyk}.
Both progressions below use the same $\PA$ axiom test and the
same proof calculus with equality. Reflection over
$A_n$ adjoins the universal closures of
$\pr_{A_n}(\code{\varphi(\dot{\vec x})})\to\varphi(\vec x)$
for arithmetic $\varphi$. A hit codes a proof of contradiction
in the union, including stage numbers and computation witnesses.
The least hit is taken among these complete codes.
External induction gives soundness of each stage, excluding
standard hits.

The iteration in \cite[Section~2.5 and Theorem~5.1]{Lelyk} takes
$B_0=\PA$, $B_{n+1}=\PA+\rf(B_n)$, whereas $A_{n+1}$ retains
all earlier axioms. For each standard $n$ we show
\[
       \PA\vdash\forall w\,\bigl(\pr_{B_n}(w)\to\pr_{A_n}(w)\bigr).
\]
At zero use the same presentation of $\PA$. Given the displayed
proof, transform a $B_{n+1}$ derivation by retaining the arithmetic
axioms and replacing each reflection axiom for $B_n$ by a derivation
from the corresponding one for $A_n$. Specialize the displayed
implication at the instance code of the very same matrix, use
the $A_n$ reflection axiom, then generalize over the parameters.
For the new axiom record stage $n+1$ and the verification
computed from the internal matrix code. Arithmetic
induction on the parameter list verifies the instantiation and
generalization, and induction on the derivation verifies the
replacement. This proves the next implication in $\PA$. Thus
every theorem of $\bigcup_n B_n$ is a theorem of $A_\omega$.

To apply the arithmetic upper bound of \cite[Theorem~5.1]{Lelyk},
take a model of the typed theory over elementary arithmetic there,
with truth predicate $T$. We verify the $\PA$ base directly
(compare \cite[Corollary~3.16]{Lelyk}). Fix a standard formula
$\varphi(x,\vec y)$ built from equations in $0,1,+,\times$,
parameters $\vec a$ and an endpoint $b$. For $i\le b$ let
$c_i=\code{\varphi(\underline i,\underline{\vec a})}$, using the
additive numerals of \cite[Definition~2.7]{Lelyk}. These words
use a fixed alphabet and have length at most a fixed multiple of
$1+b+\sum_j a_j$. In the sequence coding of \cite[Section~2.1]{Lelyk}
the position--symbol pairs therefore have an elementary bound,
and coding their set by bits costs one further exponential.
Elementary arithmetic constructs the codes by bounded induction
on the positions.

To read this table with a bounded formula, take
$d=(b+1)!\,(1+\max_{i\le b}c_i)$ and $m_i=1+(i+1)d$.
Each $m_i$ exceeds $c_i$, and the moduli are pairwise coprime
since every positive difference of indices divides $d$.
Choose $c$ with $c\bmod m_i=c_i$ for $i\le b$. At step $i$,
let $P$ be the product of the preceding moduli. Add $kP$ to
the current solution below $P$, choosing $k<m_i$ to meet the
next congruence. Indeed $P$ is coprime to $m_i$, so its residue
is nonzero. The residues of $kP$ are closed under subtraction
and arbitrary scalar multiplication modulo $m_i$, by reducing
the coefficient modulo $m_i$. Their least positive member divides
both $P$ and $m_i$ by division with remainder, so it is $1$.
This argument uses only bounded searches. The new solution
is below $Pm_i\le m_b^{b+1}$. Since $(b+1)!\le(b+1)^{b+1}$,
both $d$ and this product bound are elementary in $b,\vec a$.
Thus the induction constructing $c$ takes place entirely in
the arithmetic reduct.

With $c,d$ as parameters the formula
\[
 \psi(i)\equiv\exists u\le c\,
   \bigl(u<m_i\land\exists z\le c\,(c=zm_i+u)\land T(u)\bigr)
\]
is bounded. For $i\le b$ it says $T(c_i)$. Elementary arithmetic
verifies the values of the additive numerals, so external induction
on the fixed $\varphi$ identifies this with $\varphi(i,\vec a)$.
Bounded truth induction on $i\le b\to\psi(i)$ now gives the
induction implication at $b$ for $\varphi(x,\vec a)$.
Since $b,\vec a$ were arbitrary and
elementary arithmetic proves $x\le y\leftrightarrow\exists z\,
(x+z=y)$, this gives $\PA$ without a truth clause for order atoms.

In the coded language of
\cite[Definitions~2.7 and 3.14]{Lelyk}, translate $S(t)$ as
$1+t$, conjunction by De Morgan's law using disjunction, and
$\forall x\,F$ as $\neg\exists x\,\neg F$. Equations translate
term by term. This translation commutes with substitution and sends
$S^a0$ to the specified nested additive numeral literally.
Arithmetic induction verifies these code identities and preservation
of term values. Reading the translated sentences and setting
nonsentence values to false gives the clauses of $\C$.
Bounded induction follows by coded restrictions. Thus every
arithmetic theorem of $\C$, written in that arithmetic language,
is a theorem of $A_\omega$.

If $\C$ proved $N_f$, the union would therefore prove its own
consistency for the stated verifier. The ordinary proof predicate
of this union satisfies the same level-zero derivability conditions
used in \eqref{lob}. It extends $\PA$, admits proof concatenation,
and has an existential proof predicate with witnessed axiom checks,
so the bounded-matrix argument for \eqref{completeness} applies.
As above, such a consistency proof would imply a provability
assertion false in the standard model. Hence $\C\nvdash N_f$.
Theorem~\ref{main}(iv) applies again.
\end{proof}

\filbreak
\section*{Contributions and formalization}
Belle L.\ posed the rigidity problem, contributed definitions,
strategies, techniques and partial proofs for the original
counterexample, and directed and reviewed that work.
AI systems contributed to the proofs and developed the general
criterion for the family. They also contributed to the Lean
formalization and to the writing and review of this paper.
The \href{https://github.com/CloudyParamecium0177/AxiomaticTruth/tree/ad6140882be91c3aa6c6eb2e1111b9c4554e0d18}
{\emph{Axiomatic Truth in Lean} release v0.1.1} records the division
of work in \href{https://github.com/CloudyParamecium0177/AxiomaticTruth/blob/ad6140882be91c3aa6c6eb2e1111b9c4554e0d18/CONTRIBUTIONS.md}
{\texttt{CONTRIBUTIONS.md}}. For its own coding and programs,
the release gives Lean 4.24 proofs of the three criteria and of
an instance using a G\"odel sentence. The latter uses a presentation
of the expanded theory by propositional soundness and regularity.
The separate
supplement \texttt{RigidityConsequences.lean} proves
Corollary~\ref{arith} for the same family. For a compact presentation
of iterated reflection, the release separates a Lean 4.36 source
theorem from the Lean 4.24 result for the specified program
conditional on that source.

\end{document}